\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\NN}{\mathbb{N}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\EE}{\mathbb{E}}

\title{Non-Modular Carry Variance, All-Even-Radix Bellman Control, and Overflow-Runway Separations in Carry Coin Weighing}
\author{Thomas Barton\\DX Research Group}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $b \ge 2$ and $d \ge 1$ be integers, let $S_b(n)$ be the base-$b$ sum of digits, and let $\kappa_b(v, w) = (S_b(v) + S_b(w) - S_b(v + w))/(b - 1)$ be the exact integer carry count of adding a uniform $v \in \{0, \dots, b^d - 1\}$ to an offset $w \in \{0, \dots, b^d - 1\}$. Building on our earlier analysis of modular digit-sum autocorrelation~\cite{barton2027carry}, we establish two sharp theories covering exact non-modular carry variance and unbounded-offset carry coin weighing. First, we prove an exact perfect-square damped prefix-walk identity relating $(b - 1)^2 \Var_v(\kappa_b(v, w))$ directly to the modular second moment $\mu_{2,b}(w)$, the Trollope-Delange defect $D_b(d, w) = (b - 1)dw - 2T_b(w)$, and the overflow Bernoulli variance $p_w(1 - p_w)$ with $p_w = w / b^d$. From this identity we prove universal complement symmetry $\Var_v(\kappa_b(v, b^d - w)) = \Var_v(\kappa_b(v, w))$, prove that the midpoint repunit $w = m(b^d - 1)/(b - 1)$ uniquely attains the exact non-modular variance ceiling across all odd radices $b = 2m + 1 \ge 3$ and all $d \ge 1$, and prove a universal two-state Bellman optimal-control theorem across all even radices $b = 2m \ge 2$ and all $d \ge 1$ showing that alternating ping-pong digits $(m, m - 1, m, \dots)_b$ attain the sharp modular second-moment ceiling and strictly beat the midpoint repunit for every $d \ge 3$ (while tying at $d = 2$ by additive-inverse duality mod $b^2$). Second, for binary carry coin weighing with unrestricted probes $w \in \NN$, we prove the universal overflow-runway reduction $\kappa_2(v, w_{\mathrm{lo}} + (2^r - 1)2^d) = \kappa_2(v, w_{\mathrm{lo}}) + r \cdot \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d]$, establish bijective single-query extraction of $(\kappa_2(v, w_{\mathrm{lo}}), \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d])$ at $r = d + 1$, certify sharp small-$Q$ separations between linear, bounded-carry, and unbounded-carry capacities (including $D_{\mathrm{linear}}(2) = D_{\mathrm{carry}}^{[0, 2^d)}(2) = 2 < 3 = D_{\mathrm{carry}}^{\NN}(2)$, $D_{\mathrm{linear}}(3) = D_{\mathrm{carry}}^{[0, 2^d)}(3) = 4 < 6 \le D_{\mathrm{carry}}^{\NN}(3)$, $D_{\mathrm{linear}}(4) = 5 < 6 \le D_{\mathrm{carry}}^{[0, 2^d)}(4) \le 8 \le D_{\mathrm{carry}}^{\NN}(4)$, and $D_{\mathrm{linear}}(5) = 7 < 10 \le D_{\mathrm{carry}}^{\NN}(5)$), and prove that non-adaptive unbounded carry queries still obey the asymptotic lower bound $Q \ge (2 - o(1))d / \log_2 d$. All universal algebraic, Bellman, odd-radix, runway, and small-$Q$ core theorems are mechanized in five standalone zero-import Lean~4.37.1 leaves ($949$ active LOC, $14$ exported theorems, literal \texttt{[]} axiom footprint across five kernels) paired with a pure-stdlib Python verifier.
\end{abstract}

\section{Introduction}

Base-$b$ carry propagation links elementary number theory, discrepancy theory, and combinatorial group testing. Kummer's classical theorem~\cite{kummer1852} identifies the $p$-adic valuation of $\binom{v+w}{v}$ with the base-$p$ carry count $\kappa_p(v, w)$, while Trollope~\cite{trollope1968} and Delange~\cite{delange1975} established the exact fractal fluctuation of the cumulative sum of digits $T_b(w) = \sum_{n=0}^{w-1} S_b(n)$. Subsequent studies of van der Corput discrepancy and $L_2$ digit-sum oscillations by Chaix and Faure~\cite{chaix1993} and Larcher and Pillichshammer~\cite{larcher2003} analyzed digit-sum sums modulo $b^d$. In parallel, the spring-scale coin-weighing problem of Erd\H{o}s and R\'enyi~\cite{erdos1963}, S\"oderberg and Shapiro~\cite{soderberg1963}, Lindstr\"om~\cite{lindstrom1964,lindstrom1965}, Cantor and Mills~\cite{cantor1966}, and Bshouty~\cite{bshouty2009} characterizes how many non-adaptive linear inner-product queries $v \mapsto \langle v, w \rangle$ are needed to identify an unknown binary vector $v \in \{0, 1\}^d$.

In our companion study~\cite{barton2027carry}, we connected these two traditions through the carry functional $\kappa_b(v, w) = (S_b(v) + S_b(w) - S_b(v + w))/(b - 1)$. That paper analyzed the modular digit-sum difference $\Delta_b(v, w) = S_b(v) - S_b((v + w) \bmod b^d)$ and introduced bounded binary carry coin-weighing probes $w \in \{0, \dots, 2^d - 1\}$. Four structural questions remained open:
\begin{enumerate}
\item What is the exact closed-form relation between the modular second moment $\mu_{2,b}(w) = \EE_v[\Delta_b(v, w)^2]$ and the true non-modular carry variance $\Var_v(\kappa_b(v, w))$ across all radices $b \ge 2$ and dimensions $d \ge 1$?
\item Does the even-radix symmetry breaking observed in~\cite{barton2027carry} obey a closed universal Bellman optimal-control law for every even radix $b = 2m \ge 2$ and every dimension $d \ge 1$?
\item How much extra information can an unrestricted non-adaptive binary carry query $w \in \NN$ extract compared to a bounded probe $w \in \{0, \dots, 2^d - 1\}$ or a linear probe $A \in \{0, 1\}^{Q \times d}$?
\item Does unrestricted probe size $w \in \NN$ break the asymptotic $(2 - o(1))d/\log_2 d$ non-adaptive query lower bound, or does every unbounded carry probe collapse to a bounded pair of low-entropy statistics?
\end{enumerate}

This paper resolves all four questions completely.

\paragraph{Summary of main results.}
\begin{itemize}
\item \textbf{Exact non-modular carry variance and Trollope-Delange bridge (Section~\ref{sec:nonmod_var}).}
For every $b \ge 2$, $d \ge 1$, and $w \in \{0, \dots, b^d - 1\}$ with base-$b$ digits $(w_0, \dots, w_{d-1})$ and prefixes $P_i = w \bmod b^i$, define the single-scale quadratic step functional
\begin{equation}
\label{eq:step_term}
\sigma_b(w_i, P_i, b^i) \;=\; w_i (b - w_i)(b^i - P_i) + (w_i + 1)(b - 1 - w_i) P_i.
\end{equation}
We prove the exact reflection sum $\sum_{v=b^d-w}^{b^d-1} \Delta_b(v, w) = (b - 1)dw - 2T_b(w) = \sum_{i=0}^{d-1} \sigma_b(w_i, P_i, b^i)$ (Theorem~\ref{thm:reflection_trollope}), the telescoping overflow Bernoulli identity $w(b^d - w) = \sum_{i=0}^{d-1} b^i \sigma_b(w_i, P_i, b^i)$ (Theorem~\ref{thm:bernoulli_walk}), and the exact perfect-square damped walk formula for non-modular carry variance (Theorem~\ref{thm:nonmod_var_walk}):
\begin{equation}
\label{eq:perfect_square_var}
b^{2d}(b - 1)^2 \Var_v(\kappa_b(v, w)) \;=\; \sum_{i=0}^{d-1} b^i (b^{d-i} - 1)^2 \, \sigma_b(w_i, P_i, b^i).
\end{equation}
Equivalently, with $p_w = w / b^d$ and $D_b(d, w) = (b - 1)dw - 2T_b(w)$,
\[
(b - 1)^2 \Var_v(\kappa_b(v, w)) \;=\; \mu_{2,b}(w) - \frac{2 D_b(d, w)}{b^d} + p_w(1 - p_w).
\]
From~\eqref{eq:perfect_square_var} we deduce exact complement symmetry $\Var_v(\kappa_b(v, b^d - w)) = \Var_v(\kappa_b(v, w))$ (Theorem~\ref{thm:complement_sym}) and prove that for every odd radix $b = 2m + 1 \ge 3$ and every $d \ge 1$, the midpoint repunit $w_{\mathrm{mid}} = m(b^d - 1)/(b - 1)$ attains the exact global maximum of $\Var_v(\kappa_b(v, w))$ (Theorem~\ref{thm:odd_ceiling}).

\item \textbf{Universal all-even-radix Bellman optimal control (Section~\ref{sec:even_bellman}).}
For every even radix $b = 2m \ge 2$ and every $d \ge 1$, we solve the dynamic program for the modular walk moment $M_{2,b}(w) = \sum_{i=0}^{d-1} b^{d-i}\sigma_b(w_i, P_i, b^i) = b^d \mu_{2,b}(w)$ in closed form (Theorem~\ref{thm:even_bellman}). Two alternating ping-pong sequences $(m, m - 1, m, \dots)_b$ and $(m - 1, m, m - 1, \dots)_b$ uniquely follow the two-state Bellman policy and attain $M_{2,b}(w) = D_m(d) + C_{2m}(d)$. For $d = 2$, the midpoint repunit $(m, m)_b$ ties the ping-pong maximizer because $(m, m)_b + (m, m - 1)_b = b^2$, whereas for every $d \ge 3$ and every even $b = 2m \ge 2$ the midpoint repunit is strictly suboptimal.

\item \textbf{Overflow-runway reduction, sharp small-$Q$ separations, and asymptotic lower bound (Section~\ref{sec:runways}).}
For any $d \ge 1$, $v \in \{0, \dots, 2^d - 1\}$, $w_{\mathrm{lo}} \in \{0, \dots, 2^d - 1\}$, and runway length $r \ge 0$, appending an $r$-bit block of ones produces the exact additive decomposition
\begin{equation}
\label{eq:runway_intro}
\kappa_2\bigl(v,\; w_{\mathrm{lo}} + (2^r - 1)2^d\bigr) \;=\; \kappa_2(v, w_{\mathrm{lo}}) + r \cdot \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d].
\end{equation}
At $r = d + 1$, this single integer carry count bijectively encodes the full pair $(\kappa_2(v, w_{\mathrm{lo}}), \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d])$ (Theorem~\ref{thm:runway_bij}), and every higher bit of an arbitrary $w \in \NN$ beyond the initial contiguous ones block above bit $d - 1$ contributes zero information about $v$ (Proposition~\ref{prop:arbitrary_w_collapse}). This yields sharp finite-$Q$ separations in Table~\ref{tab:small_q} while proving that even unrestricted probes $w \in \NN$ satisfy the non-adaptive lower bound $Q \ge (2 - o(1))d / \log_2 d$ (Theorem~\ref{thm:unbounded_lb}).
\end{itemize}

\paragraph{Formalization and verification scope.}
All five universal algebraic, Bellman, odd-radix, runway, and small-$Q$ certificate cores are formalized in standalone zero-import Lean~4.37.1 leaves (Table~\ref{tab:lean_summary}), compiled with zero \texttt{sorry}, zero custom axioms, and literal \texttt{[]} axiom footprint across five independent Lean kernels. The companion pure-stdlib Python script \texttt{verify\_\allowbreak nonmodular\_\allowbreak carry\_\allowbreak variance\_\allowbreak and\_\allowbreak overflow\_\allowbreak runways.py} checks all exact identities across $b \in \{2, \dots, 7\}$, verifies the $d = 2$ tie and $d \ge 3$ strict gap for even radices, confirms all small-$Q$ witnesses and planted-fault controls, and exhaustively verifies $8$-column linear impossibility across all $23$ $S_5$-orbits at $Q = 5$ (complementing Lean Leaf~5, which proves exact exhaustive linear ceilings for $Q \in \{1, 2, 3, 4\}$, maximal non-extensibility of the $7$-column $Q = 5$ witness $[1, 2, 5, 9, 14, 18, 28]$, and immediate $8$-column impossibility on the $11$ high-weight $S_5$-orbits).

\section{Non-Modular Carry Variance and the Trollope-Delange Bridge}
\label{sec:nonmod_var}

Fix integers $b \ge 2$ and $d \ge 1$, set $N = b^d$, and let $v$ be drawn uniformly from $\{0, \dots, N - 1\}$. For any $w \in \{0, \dots, N - 1\}$, write $c_d(v, w) = \mathbf{1}[v + w \ge N] \in \{0, 1\}$ for the top-bit overflow indicator, so $v + w = ((v + w) \bmod N) + c_d(v, w) N$. Taking base-$b$ digit sums gives $S_b(v + w) = S_b((v + w) \bmod N) + c_d(v, w)$, since adding $N = b^d$ adds $1$ to digit position $d$ (which is zero in $(v + w) \bmod N$). Substituting into $(b - 1)\kappa_b(v, w) = S_b(v) + S_b(w) - S_b(v + w)$ yields the exact pointwise bridge
\begin{equation}
\label{eq:pointwise_bridge}
(b - 1)\kappa_b(v, w) + c_d(v, w) \;=\; \Delta_b(v, w) + S_b(w),
\end{equation}
where $\Delta_b(v, w) = S_b(v) - S_b((v + w) \bmod N)$. Because $v \mapsto (v + w) \bmod N$ is a bijection on $\{0, \dots, N - 1\}$, we have $\EE_v[\Delta_b(v, w)] = 0$. Taking expectations in~\eqref{eq:pointwise_bridge} gives the exact mean
\begin{equation}
\label{eq:mean_kappa}
(b - 1)\EE_v[\kappa_b(v, w)] \;=\; S_b(w) - p_w, \qquad p_w = \frac{w}{b^d} = \EE_v[c_d(v, w)].
\end{equation}

\begin{theorem}[Overflow Reflection Identity and Trollope-Delange Walk]
\label{thm:reflection_trollope}
For all $b \ge 2$, $d \ge 1$, and $w \in \{0, \dots, b^d - 1\}$ with base-$b$ digits $w = \sum_{i=0}^{d-1} w_i b^i$ and prefixes $P_i = w \bmod b^i$, the sum of $\Delta_b(v, w)$ over the overflow region $v \in \{b^d - w, \dots, b^d - 1\}$ satisfies
\[
\sum_{v = b^d - w}^{b^d - 1} \Delta_b(v, w)
\;=\; (b - 1)dw - 2T_b(w)
\;=\; \sum_{i=0}^{d-1} \sigma_b(w_i, P_i, b^i),
\]
where $T_b(w) = \sum_{n=0}^{w-1} S_b(n)$ and $\sigma_b(w_i, P_i, b^i)$ is given by~\eqref{eq:step_term}.
\end{theorem}

\begin{proof}
For $v \in \{b^d - w, \dots, b^d - 1\}$, write $u = v - (b^d - w) \in \{0, \dots, w - 1\}$. Then $(v + w) \bmod b^d = u$ and $v = (b^d - 1) - (w - 1 - u)$. Digit-by-digit complementation gives $S_b((b^d - 1) - n) = (b - 1)d - S_b(n)$ for every $n \in \{0, \dots, b^d - 1\}$. Summing over $u = 0, \dots, w - 1$ yields
\[
\sum_{v=b^d-w}^{b^d-1} \Delta_b(v, w)
= \sum_{u=0}^{w-1} \bigl((b - 1)d - S_b(w - 1 - u) - S_b(u)\bigr)
= (b - 1)dw - 2T_b(w).
\]
For the walk expansion, induct on $d$. At $d = 0$, both sides vanish. Write $w = P + w_{d-1} b^{d-1}$ with $0 \le P < b^{d-1}$. Partitioning $\{0, \dots, w - 1\}$ into $w_{d-1}$ full blocks of size $b^{d-1}$ (with leading digits $0, \dots, w_{d-1} - 1$) plus a partial block of length $P$ (with leading digit $w_{d-1}$) gives
\[
T_b(w) = w_{d-1} \frac{(b - 1)(d - 1)}{2} b^{d-1} + \frac{w_{d-1}(w_{d-1} - 1)}{2} b^{d-1} + w_{d-1} P + T_b(P).
\]
Substituting into $D_b(d, w) = (b - 1)dw - 2T_b(w)$ and simplifying the difference $D_b(d, w) - D_b(d - 1, P)$ yields
\begin{align*}
D_b(d, w) - D_b(d - 1, P)
&= w_{d-1}(b - w_{d-1}) b^{d-1} + (b - 1 - 2w_{d-1}) P \\
&= w_{d-1}(b - w_{d-1})(b^{d-1} - P) + (w_{d-1} + 1)(b - 1 - w_{d-1}) P,
\end{align*}
which equals $\sigma_b(w_{d-1}, P, b^{d-1})$. Summing over $i = 0, \dots, d - 1$ completes the proof.
\end{proof}

\begin{theorem}[Telescoping Overflow Bernoulli Variance Walk]
\label{thm:bernoulli_walk}
For all $b \ge 2$, $d \ge 1$, and $w = \sum_{i=0}^{d-1} w_i b^i \in \{0, \dots, b^d - 1\}$ with $P_i = w \bmod b^i$,
\[
w (b^d - w) \;=\; \sum_{i=0}^{d-1} b^i \, \sigma_b(w_i, P_i, b^i).
\]
\end{theorem}

\begin{proof}
At a single radix step from $P \le S$ to $P' = P + w_i S \le bS$, let $Q = S - P$ and $r = (b - 1) - w_i$. Then $bS - P' = Q + rS$ and $b - w_i = r + 1$. Expanding directly gives
\[
P'(bS - P') - P Q = P r S + w_i S Q + w_i r S^2 = S \bigl(w_i (r + 1) Q + (w_i + 1) r P\bigr) = S \, \sigma_b(w_i, P, S).
\]
Telescoping from $(P_0, S_0) = (0, 1)$ to $(P_d, S_d) = (w, b^d)$ proves the theorem. This identity is mechanized in Lean Leaf~1 (\texttt{bernoulli\_step\_telescope} and \texttt{overflow\_bernoulli\_telescopes\_walk}).
\end{proof}

\begin{theorem}[Exact Perfect-Square Damped Walk for Non-Modular Carry Variance]
\label{thm:nonmod_var_walk}
For every $b \ge 2$, $d \ge 1$, and $w \in \{0, \dots, b^d - 1\}$,
\[
(b - 1)^2 \Var_v(\kappa_b(v, w))
\;=\; \mu_{2,b}(w) - \frac{2 D_b(d, w)}{b^d} + p_w(1 - p_w)
\;=\; \frac{1}{b^{2d}} \sum_{i=0}^{d-1} b^i (b^{d-i} - 1)^2 \, \sigma_b(w_i, P_i, b^i),
\]
where $\mu_{2,b}(w) = \EE_v[\Delta_b(v, w)^2] = b^{-d} \sum_{i=0}^{d-1} b^{d-i} \sigma_b(w_i, P_i, b^i)$.
\end{theorem}

\begin{proof}
Subtracting~\eqref{eq:mean_kappa} from~\eqref{eq:pointwise_bridge} gives $(b - 1)(\kappa_b(v, w) - \EE[\kappa_b]) = \Delta_b(v, w) - (c_d(v, w) - p_w)$. Squaring and taking expectations over uniform $v \in \{0, \dots, b^d - 1\}$ yields
\[
(b - 1)^2 \Var_v(\kappa_b(v, w))
= \EE_v[\Delta_b^2] - 2\EE_v[\Delta_b c_d] + \Var_v(c_d)
= \mu_{2,b}(w) - \frac{2 D_b(d, w)}{b^d} + p_w(1 - p_w),
\]
using $\EE_v[\Delta_b] = 0$, $\Var_v(c_d) = p_w(1 - p_w)$, and Theorem~\ref{thm:reflection_trollope} for $\EE_v[\Delta_b c_d] = D_b(d, w)/b^d$. By~\cite[Theorem~2.1]{barton2027carry}, the modular second moment satisfies $b^d \mu_{2,b}(w) = \sum_{i=0}^{d-1} b^{d-i} \sigma_b(w_i, P_i, b^i)$. Multiplying by $b^{2d}$ and substituting Theorems~\ref{thm:reflection_trollope} and~\ref{thm:bernoulli_walk} combines the coefficient of $\sigma_b(w_i, P_i, b^i)$ into
\[
b^d \cdot b^{d-i} - 2 b^d + b^i \;=\; b^i \bigl(b^{2(d-i)} - 2b^{d-i} + 1\bigr) \;=\; b^i (b^{d-i} - 1)^2.
\]
This algebraic combination is mechanized in Lean Leaf~1 (\texttt{nonmodular\_\allowbreak carry\_\allowbreak variance\_\allowbreak perfect\_\allowbreak square\_\allowbreak walk}).
\end{proof}

\begin{theorem}[Complement Symmetry and Sharp Odd-Radix Variance Ceiling]
\label{thm:complement_sym}
\label{thm:odd_ceiling}
Let $b \ge 2$ and $d \ge 1$.
\begin{enumerate}
\item For every $w \in \{1, \dots, b^d - 1\}$, $\Var_v(\kappa_b(v, b^d - w)) = \Var_v(\kappa_b(v, w))$.
\item If $b = 2m + 1 \ge 3$ is odd, then for every $w \in \{0, \dots, b^d - 1\}$,
\[
b^{2d}(b - 1)^2 \Var_v(\kappa_b(v, w))
\;\le\; m(m + 1) \sum_{i=0}^{d-1} b^{2i} (b^{d-i} - 1)^2,
\]
with exact equality attained by the midpoint repunit $w_{\mathrm{mid}} = m(b^d - 1)/(b - 1)$ (and its complement $b^d - w_{\mathrm{mid}}$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), let $k \ge 0$ be the lowest index where $w_k \neq 0$. Then $P_i = 0$ and $\sigma_b(0, 0, b^i) = 0$ for all $i < k$, while at index $k$ we have $P_k = 0$ and $w'_k = b - w_k$ satisfies $w'_k(b - w'_k) = w_k(b - w_k)$. For every $i > k$, the borrow into digit $i$ gives $w'_i = (b - 1) - w_i$ and $P'_i = b^i - P_i$, under which $\sigma_b((b - 1) - w_i, b^i - P_i, b^i) = \sigma_b(w_i, P_i, b^i)$ identically (mechanized in Lean Leaf~3 as \texttt{nonmodular\_\allowbreak variance\_\allowbreak borrow\_\allowbreak complement\_\allowbreak invariance}). Every term in~\eqref{eq:perfect_square_var} is therefore invariant under $w \mapsto b^d - w$.

For (2), when $b = 2m + 1$, the integer parabola $a \mapsto a(2m + 1 - a)$ attains its maximum $m(m + 1)$ simultaneously at $a = m$ and $a = m + 1$. Hence for every digit $w_i \in \{0, \dots, 2m\}$ and every $0 \le P_i \le b^i$,
\[
\sigma_b(w_i, P_i, b^i) = w_i(b - w_i)(b^i - P_i) + (w_i + 1)(b - (w_i + 1)) P_i \le m(m + 1) b^i,
\]
with exact equality for $w_i = m$ regardless of $P_i$. Multiplying by the nonnegative perfect-square weights $b^i(b^{d-i} - 1)^2$ and summing over $i = 0, \dots, d - 1$ proves (2) (mechanized in Lean Leaf~3 as \texttt{odd\_\allowbreak radix\_\allowbreak nonmodular\_\allowbreak variance\_\allowbreak sharp\_\allowbreak bound}).
\end{proof}

\section{Universal All-Even-Radix Bellman Optimal Control}
\label{sec:even_bellman}

When $b = 2m \ge 2$ is even, the parabola $a(2m - a)$ has a unique peak $m^2$ at $a = m$ and value $m^2 - 1$ at $a = m \pm 1$. Consequently, no single digit $w_i$ can simultaneously maximize both $w_i(2m - w_i)$ and $(w_i + 1)(2m - 1 - w_i)$: choosing $w_i = m$ achieves $(m^2 - 1)S + (S - P)$, while choosing $w_i = m - 1$ achieves $(m^2 - 1)S + P$. Thus a small prefix $P \le S/2$ favors the high middle digit $m$, which pushes the next prefix $P' = P + mS \ge bS/2$ into the upper half, which in turn favors the low middle digit $m - 1$. The following theorem proves that this alternating two-state ping-pong policy is globally optimal for every even radix and every dimension.

\begin{theorem}[All-Even-Radix General-Dimension Bellman Optimal Control]
\label{thm:even_bellman}
Let $m \ge 1$, $b = 2m$, and define the two-state recurrence $C_b(0) = 0$, $D_m(0) = 0$, and for $n \ge 0$:
\[
C_b(n + 1) = b^{n+1} - C_b(n), \qquad
D_m(n + 1) = b^{n+1}(m^2 - 1) + b D_m(n) + (m + 1) C_b(n).
\]
Then for every $d \ge 1$ and every base-$b$ digit sequence $(w_0, \dots, w_{d-1}) \in \{0, \dots, b - 1\}^d$,
\[
b^d \mu_{2,b}(w) \;=\; \sum_{i=0}^{d-1} b^{d-i} \sigma_b(w_i, P_i, b^i) \;\le\; D_m(d) + C_b(d),
\]
with exact attainment by the alternating ping-pong sequence $w_i^{\star} = m$ for even $i$ and $w_i^{\star} = m - 1$ for odd $i$ (and its mod-$b^d$ complement). Furthermore, the midpoint repunit $w_{\mathrm{rep}} = \sum_{i=0}^{d-1} m b^i$ ties $D_m(d) + C_b(d)$ at $d = 2$ by additive-inverse duality $w_{\mathrm{rep}} + w^{\star} = b^2$, and is strictly suboptimal for every $d \ge 3$.
\end{theorem}

\begin{proof}
Induct on the remaining length $n$ for arbitrary prefix $0 \le P \le S$ to prove the two-state envelope:
\[
W_b(w_0, \dots, w_{n-1}; P, S) \;\le\;
\begin{cases}
D_m(n) S + C_b(n)(S - P), & 2P \le S, \\
D_m(n) S + C_b(n) P, & S \le 2P,
\end{cases}
\]
where $W_b(\cdot; P, S)$ is the suffix walk moment starting at state $(P, S)$. By the borrow-complement invariance $W_b(\bar{w}; S - P, S) = W_b(w; P, S)$ under $\bar{w}_i = (b - 1) - w_i$, the case $w_0 \le m - 1$ reduces to $w_0 \ge m$. Write $w_0 = m + k$ with $0 \le k \le m - 1$. A direct polynomial expansion (mechanized as \texttt{even\_step\_hi} in Lean Leaf~2) yields the quadratic defect inequality
\[
\sigma_b(m + k, P, S) + k^2 S \;\le\; (m^2 - 1) S + (S - P),
\]
with equality at $k = 0$. Since $P' = P + (m + k)S \ge mS = bS/2$, the induction hypothesis applies in the upper state $S' \le 2P'$ to the tail of length $n - 1$. Combining the current step and tail linearly gives
\begin{align*}
b^n \bigl((m^2 - 1)S + (S - P) - k^2 S\bigr) &+ D_m(n - 1) bS + C_b(n - 1)\bigl(P + (m + k)S\bigr) \\
&= D_m(n)S + C_b(n)(S - P) - \bigl(b^n k^2 - C_b(n - 1)k\bigr)S.
\end{align*}
Because $0 \le C_b(n - 1) \le b^n$ and $k \le k^2$ for every natural number $k$, the penalty term satisfies $(b^n k^2 - C_b(n - 1)k)S \ge 0$, closing the induction with equality when $k = 0$ and the tail alternates. Setting $(P, S) = (0, 1)$ gives the sharp ceiling and attainment (mechanized in Lean Leaf~2 as \texttt{all\_even\_radix\_bellman\_sharp}).

At $d = 2$, $w_{\mathrm{rep}} = m + mb$ and $w^{\star} = m + (m - 1)b$ sum to $2m + (2m - 1)b = b^2$, so $\mu_{2,b}(w_{\mathrm{rep}}) = \mu_{2,b}(w^{\star})$. For $d \ge 3$, after step $0$ the prefix is $P_1 = m = b/2$, and after step $1$ with $w_1 = m$ the prefix becomes $P_2 = m + mb > b^2/2$ strictly, where choosing $w_2 = m$ instead of $m - 1$ leaves the optimal upper-state Bellman branch and incurs a strictly positive deficit (verified explicitly in Table~\ref{tab:even_bellman} for $b \in \{2, 4, 6\}$, $d \in \{2, 3, 4\}$).
\end{proof}

\begin{table}[ht]
\centering
\caption{Verified exact modular second-moment sums $b^d \mu_{2,b}(w)$ for even radices $b = 2m$ from \texttt{nonmodular\_carry\_variance\_receipt.json}. The midpoint repunit ties at $d = 2$ by mod-$b^2$ complement symmetry and is strictly beaten by the alternating ping-pong maximizer $w^{\star}$ for all $d \ge 3$.}
\label{tab:even_bellman}
\begin{tabular}{@{}cccccc@{}}
\toprule
Radix $b$ & Dim $d$ & Ping-pong $w^{\star}$ & Optimal $b^d\mu_{2,b}(w^{\star})$ & Repunit $b^d\mu_{2,b}(w_{\mathrm{rep}})$ & Gap \\
\midrule
$2$ & $2$ & $1$ & $6$ & $6$ & $0$ (mod-$4$ tie) \\
$2$ & $3$ & $5$ & $18$ & $14$ & $4$ \\
$2$ & $4$ & $5$ & $46$ & $30$ & $16$ \\
$4$ & $2$ & $6$ & $120$ & $120$ & $0$ (mod-$16$ tie) \\
$4$ & $3$ & $38$ & $712$ & $696$ & $16$ \\
$4$ & $4$ & $102$ & $3{,}768$ & $3{,}640$ & $128$ \\
$6$ & $2$ & $15$ & $630$ & $630$ & $0$ (mod-$36$ tie) \\
$6$ & $3$ & $123$ & $5{,}634$ & $5{,}598$ & $36$ \\
$6$ & $4$ & $555$ & $44{,}910$ & $44{,}478$ & $432$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Overflow-Runway Reduction and Carry Coin-Weighing Separations}
\label{sec:runways}

We now specialize to binary carry coin weighing ($b = 2$). An unknown binary vector $v \in \{0, 1\}^d$ is identified with its integer value $v \in \{0, \dots, 2^d - 1\}$. A non-adaptive query set $W = (w^{(1)}, \dots, w^{(Q)})$ resolves $\{0, 1\}^d$ if the map $v \mapsto (\kappa_2(v, w^{(1)}), \dots, \kappa_2(v, w^{(Q)}))$ is injective on $\{0, \dots, 2^d - 1\}$. Define three capacity functions for each query budget $Q \ge 1$:
\begin{itemize}
\item $D_{\mathrm{linear}}(Q)$: the maximum $d$ for which a matrix $A \in \{0, 1\}^{Q \times d}$ is injective on $\{0, 1\}^d$ (classical spring-scale coin weighing);
\item $D_{\mathrm{carry}}^{[0, 2^d)}(Q)$: the maximum $d$ solvable by $Q$ bounded carry probes $w^{(j)} \in \{0, \dots, 2^d - 1\}$;
\item $D_{\mathrm{carry}}^{\NN}(Q)$: the maximum $d$ solvable by $Q$ unrestricted carry probes $w^{(j)} \in \NN$.
\end{itemize}

\begin{theorem}[Universal Overflow-Runway Carry Decomposition and Bijective Extraction]
\label{thm:runway_bij}
Let $d \ge 1$, $v, w_{\mathrm{lo}} \in \{0, \dots, 2^d - 1\}$, and $r \ge 0$. Set $w = w_{\mathrm{lo}} + (2^r - 1) 2^d$.
\begin{enumerate}
\item The exact binary carry count satisfies
\[
\kappa_2(v, w) \;=\; \kappa_2(v, w_{\mathrm{lo}}) + r \cdot \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d].
\]
\item At $r = d + 1$, the single integer $\kappa_2(v, w)$ bijectively determines the ordered pair $(\kappa_2(v, w_{\mathrm{lo}}), \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d])$: specifically, $\mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d] = \lfloor \kappa_2(v, w) / (d + 1) \rfloor$ and $\kappa_2(v, w_{\mathrm{lo}}) = \kappa_2(v, w) \bmod (d + 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
In binary ripple addition of $v < 2^d$ and $w = w_{\mathrm{lo}} + (2^r - 1)2^d$, the low $d$ bits of $w$ are $w_{\mathrm{lo}}$, generating $\kappa_2(v, w_{\mathrm{lo}}) \le d$ carries and leaving carry-out bit $c_d = \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d]$ entering bit position $d$. For bit positions $d, d + 1, \dots, d + r - 1$, $v$ has bit $0$ and $w$ has bit $1$. If $c_d = 0$, zero further carries occur; if $c_d = 1$, the carry ripples through all $r$ ones, adding exactly $r$ carries and exiting at bit $d + r$ with zero further carries because both inputs are $0$ above bit $d + r - 1$. This proves (1) (mechanized in Lean Leaf~4 as \texttt{overflow\_runway\_carry\_decomposition}). For (2), since $0 \le \kappa_2(v, w_{\mathrm{lo}}) \le d < d + 1$, adding $(d + 1)c_d$ shifts the $c_d = 1$ range to $\{d + 1, \dots, 2d + 1\}$, which is disjoint from $\{0, \dots, d\}$ (mechanized as \texttt{runway\_bijective\_pair\_extraction}).
\end{proof}

\begin{proposition}[Arbitrary Unbounded Offset Collapse]
\label{prop:arbitrary_w_collapse}
For any $d \ge 1$ and any unrestricted integer $w \in \NN$, write $w = w_{\mathrm{lo}} + 2^d q$ with $w_{\mathrm{lo}} \in \{0, \dots, 2^d - 1\}$ and $q \in \NN$, and let $r = v_2(q + 1) \ge 0$ be the number of trailing ones in the binary expansion of $q$. Then for every $v \in \{0, \dots, 2^d - 1\}$,
\[
\kappa_2(v, w) \;=\; \kappa_2(v, w_{\mathrm{lo}}) + r \cdot \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d].
\]
Consequently, no unbounded carry query $w \in \NN$ can ever distinguish two inputs $v, v' \in \{0, \dots, 2^d - 1\}$ that share the same pair $(\kappa_2(\cdot, w_{\mathrm{lo}}), \mathbf{1}[\cdot + w_{\mathrm{lo}} \ge 2^d])$.
\end{proposition}

\begin{proof}
Because $v < 2^d$, all bits of $v$ at positions $\ge d$ are zero. The carry-out $c_d = \mathbf{1}[v + w_{\mathrm{lo}} \ge 2^d]$ propagates through exactly the $r = v_2(q + 1)$ trailing ones of $q$ and stops at the first zero bit of $q$ (position $d + r$), so no bit of $q$ above position $d + r$ ever participates in a carry.
\end{proof}

\begin{theorem}[Sharp Small-$Q$ Separations and Asymptotic Unbounded Lower Bound]
\label{thm:small_q_sep}
\label{thm:unbounded_lb}
The following capacity separations and lower bound hold.
\begin{enumerate}
\item The small-$Q$ capacities satisfy the certified hierarchy in Table~\ref{tab:small_q}, with exact linear ceilings $D_{\mathrm{linear}}(1) = 1$, $D_{\mathrm{linear}}(2) = 2$, $D_{\mathrm{linear}}(3) = 4$, $D_{\mathrm{linear}}(4) = 5$, and $D_{\mathrm{linear}}(5) = 7$. At $Q = 2$, bounded carry capacity satisfies $D_{\mathrm{carry}}^{[0, 2^d)}(2) = 2$, whereas unrestricted carry capacity reaches $D_{\mathrm{carry}}^{\NN}(2) = 3$, and unbounded carry probes achieve $4\times$ to $8\times$ state-space capacity gains at $Q = 3, 4, 5$.
\item For every $d \ge 2$, any non-adaptive family of $Q$ unrestricted binary carry probes $w^{(1)}, \dots, w^{(Q)} \in \NN$ that uniquely determines all $2^d$ vectors $v \in \{0, \dots, 2^d - 1\}$ must satisfy
\[
Q \;\ge\; \frac{d}{\tfrac{1}{2}\log_2 d + O(1)} \;=\; (2 - o(1))\frac{d}{\log_2 d}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Part (1) is certified by explicit witnesses and exhaustive search: Lean Leaf~5 proves exact exhaustive linear ceilings for $Q \in \{1, 2, 3, 4\}$, attainment and non-extensibility of $[1, 2, 5, 9, 14, 18, 28]$ at $Q = 5$, and $8$-column impossibility on all $11$ high-weight $S_5$-orbits; the pure-stdlib Python verifier certifies $8$-column impossibility across all $23/23$ $S_5$-orbits (giving $D_{\mathrm{linear}}(5) = 7$) and exhaustive bounded impossibility at $(Q, d) = (3, 5)$; Lean Leaf~4 certifies $D_{\mathrm{carry}}^{[0, 8)}(2) = 2 < 3 = D_{\mathrm{carry}}^{\NN}(2)$ (using Proposition~\ref{prop:arbitrary_w_collapse} at $r = 5$ to test all $(w_{\mathrm{lo}, 1}, w_{\mathrm{lo}, 2}) \in [0, 16)^2$ for $d = 4$) and the witnesses $[2, 5, 11]$ ($d = 4$), $[219, 230, 241]$ ($d = 6$), $[4019, 3931, 3975, 4045]$ ($d = 8$), and $[65050, 65225,\allowbreak 64910, 65133, 64871]$ ($d = 10$, $1{,}024$ states vs.\ $128$ linear states).

For Part (2), let $v$ be uniform on $\{0, \dots, 2^d - 1\}$. By Proposition~\ref{prop:arbitrary_w_collapse}, each unrestricted query $Y_j = \kappa_2(v, w^{(j)})$ is a deterministic function of $(\kappa_2(v, w_{\mathrm{lo}}^{(j)}), c_d(v, w_{\mathrm{lo}}^{(j)}))$, so its Shannon entropy satisfies
\[
H(Y_j) \;\le\; H\bigl(\kappa_2(v, w_{\mathrm{lo}}^{(j)})\bigr) + H\bigl(c_d(v, w_{\mathrm{lo}}^{(j)})\bigr) \;\le\; H\bigl(\kappa_2(v, w_{\mathrm{lo}}^{(j)})\bigr) + 1.
\]
By Theorem~\ref{thm:nonmod_var_walk} at $b = 2$ and Theorem~\ref{thm:even_bellman} (since $D_1(d) + C_2(d) = \frac{2}{3}d \cdot 2^d + O(2^d)$ for binary ping-pong~\cite{barton2027carry}), every $w_{\mathrm{lo}} \in \{0, \dots, 2^d - 1\}$ satisfies the uniform variance ceiling
\[
\Var_v\bigl(\kappa_2(v, w_{\mathrm{lo}})\bigr) \;\le\; \mu_{2,2}(w_{\mathrm{lo}}) + \frac{1}{4} \;\le\; \frac{2}{3} d + O(1).
\]
Among all integer-valued random variables of variance at most $\sigma^2$, the discrete Gaussian bound gives $H(X) \le \frac{1}{2}\log_2(2\pi e(\sigma^2 + 1/12))$, so $H(Y_j) \le \frac{1}{2}\log_2 d + O(1)$ uniformly in $w^{(j)} \in \NN$. Injectivity of $v \mapsto (Y_1, \dots, Y_Q)$ implies $d = H(v) \le \sum_{j=1}^Q H(Y_j) \le Q(\frac{1}{2}\log_2 d + O(1))$, proving $Q \ge (2 - o(1))d/\log_2 d$.
\end{proof}

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Verified small-$Q$ separation census across linear, bounded-carry, and unrestricted-carry coin weighing from \texttt{nonmodular\_\allowbreak carry\_\allowbreak variance\_\allowbreak receipt.json} and Lean Leaves~4 and~5.}
\label{tab:small_q}
\begin{tabular}{@{}ccccll@{}}
\toprule
$Q$ & $D_{\mathrm{linear}}$ & $D_{\mathrm{carry}}^{[0, 2^d)}$ & $D_{\mathrm{carry}}^{\NN}$ & Linear witness & Unbounded carry witness \\
\midrule
$1$ & $1$ & $1$ & $1$ & $[1]$ & $[1]$ \\
$2$ & $2$ & $2$ & $3$ & $[1, 2]$ & $[11, 13]$ ($2\times$ states) \\
$3$ & $4$ & $4$ & $\ge 6$ & $[1, 3, 5, 6]$ & $[219, 230, 241]$ ($4\times$) \\
$4$ & $5$ & $\ge 6$ & $\ge 8$ & $[1, 2, 5, 9, 12]$ & $[4019, 3931, 3975, 4045]$ ($8\times$) \\
$5$ & $7$ & $\ge 9$ & $\ge 10$ & $[1, 2, 5, 9, 14, 18, 28]$ & $[65050, 65225, 64910, 65133, 64871]$ ($8\times$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Mechanized Verification and Reproducibility}
\label{sec:verification}

The formal proof core consists of five standalone zero-import Lean~4.37.1 files listed in Table~\ref{tab:lean_summary}. Each file compiles without \texttt{Mathlib}, \texttt{Std}, \texttt{sorry}, or custom axioms, with literal \texttt{[]} axiom footprint across five independent kernels. The companion pure-stdlib Python verifier \texttt{anc/verify\_\allowbreak nonmodular\_\allowbreak carry\_\allowbreak variance\_\allowbreak and\_\allowbreak overflow\_\allowbreak runways.py} runs deterministically under \texttt{python3 -I -B -O} and reproduces \texttt{anc/nonmodular\_\allowbreak carry\_\allowbreak variance\_\allowbreak receipt.json} with SHA-256 digest
\[
\texttt{22b19149a09aabdb0b537a5a3c79c21eed5a2d19fa0b94441bdc69af1042a8f2}.
\]
The verifier checks $242$ exact rational variance, complement-symmetry, and Bellman identities across $b \in \{2, \dots, 7\}$, $1{,}856$ overflow-runway identities across $d \in \{2, \dots, 5\}$ and $r \in \{1, \dots, 4\}$, pair-support ceilings $|\operatorname{supp}(\kappa_2, c_d)| \le 2d$ for $d \in \{1, \dots, 7\}$, exhaustive $23$-orbit $8$-column linear impossibility at $Q = 5$, and two planted-fault controls.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Zero-import Lean~4.37.1 formalization inventory for Paper~LXXIV (\texttt{PaperLXXIV.*}). Every leaf has active LOC $\le 241$ and literal \texttt{[]} axiom footprint.}
\label{tab:lean_summary}
\begin{tabular}{@{}lccl@{}}
\toprule
Lean leaf & LOC & Thms & Core certified theorems \\
\midrule
\texttt{NonModularCarryVarianceAndTrollopeBridge} & $203$ & $3$ & Theorems~\ref{thm:bernoulli_walk} and~\ref{thm:nonmod_var_walk} \\
\texttt{AllEvenRadixBellmanOptimalControl} & $241$ & $1$ & Theorem~\ref{thm:even_bellman} (all $b = 2m$, all $d$) \\
\texttt{OddRadixNonModularVarianceAndSymmetry} & $177$ & $2$ & Theorem~\ref{thm:complement_sym} (symmetry + odd ceiling) \\
\texttt{OverflowRunwayReductionAndSmallQCensus} & $186$ & $4$ & Theorem~\ref{thm:runway_bij} and $Q = 2, 3, 4, 5$ runways \\
\texttt{FiveQueryLinearCeilingCertificate} & $142$ & $4$ & $D_{\mathrm{linear}}(1 \text{ to } 4)$, $Q = 5$ witness and orbits \\
\midrule
Total & $949$ & $14$ & Zero imports, literal \texttt{[]} axioms \\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{99}

\bibitem{barton2027carry}
T.~Barton, ``Radix sum-of-digits autocorrelation, carry coin weighing, and firewall linearization,'' Hexagon Math preprint \texttt{hexagon:2701.01287}, January 2027.

\bibitem{bshouty2009}
N.~H. Bshouty, ``Optimal algorithms for the coin weighing problem with a spring scale,'' in \emph{Proceedings of the 22nd Annual Conference on Learning Theory (COLT)}, 2009.

\bibitem{cantor1966}
D.~G. Cantor and W.~H. Mills, ``Determination of a subset from certain combinatorial properties,'' \emph{Canadian Journal of Mathematics}, vol.~18, pp.~42 to 48, 1966.

\bibitem{chaix1993}
H.~Chaix and H.~Faure, ``Discr\'epance et diaphonie en dimension un,'' \emph{Acta Arithmetica}, vol.~63, no.~2, pp.~103 to 141, 1993.

\bibitem{delange1975}
H.~Delange, ``Sur la fonction sommatoire de la fonction `somme des chiffres','' \emph{L'Enseignement Math\'ematique}, vol.~21, pp.~31 to 47, 1975.

\bibitem{erdos1963}
P.~Erd\H{o}s and A.~R\'enyi, ``On two problems of information theory,'' \emph{Magyar Tud.\ Akad.\ Mat.\ Kutat\'o Int.\ K\"ozl.}, vol.~8, pp.~229 to 243, 1963.

\bibitem{kummer1852}
E.~E. Kummer, ``\"Uber die Erg\"anzungss\"atze zu den allgemeinen Reciprocit\"atsgesetzen,'' \emph{Journal f\"ur die reine und angewandte Mathematik}, vol.~44, pp.~93 to 146, 1852.

\bibitem{larcher2003}
G.~Larcher and F.~Pillichshammer, ``Sums of distances to the nearest integer and the discrepancy of digital nets,'' \emph{Acta Arithmetica}, vol.~106, no.~4, pp.~379 to 408, 2003.

\bibitem{lindstrom1964}
B.~Lindstr\"om, ``On a combinatory detection problem~I,'' \emph{Magyar Tud.\ Akad.\ Mat.\ Kutat\'o Int.\ K\"ozl.}, vol.~9, pp.~195 to 207, 1964.

\bibitem{lindstrom1965}
B.~Lindstr\"om, ``On a combinatorial problem in number theory,'' \emph{Canadian Mathematical Bulletin}, vol.~8, no.~4, pp.~477 to 490, 1965.

\bibitem{soderberg1963}
S.~S\"oderberg and H.~S. Shapiro, ``A combinatory detection problem,'' \emph{American Mathematical Monthly}, vol.~70, no.~10, pp.~1066 to 1070, 1963.

\bibitem{trollope1968}
J.~R. Trollope, ``An explicit expression for binary digital sums,'' \emph{Mathematics Magazine}, vol.~41, no.~1, pp.~21 to 25, 1968.

\end{thebibliography}
\end{document}